\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{libertinus}
\usepackage{libertinust1math}
\usepackage{microtype}
\usepackage{booktabs,array,enumitem}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{xcolor,graphicx}
\graphicspath{{figures/}}
\definecolor{link}{HTML}{1757AC}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={New lower bounds for Schur numbers, weak Schur numbers and R\_9(3) from symmetric towers},pdfauthor={Adam McKenna, Caldera Prime}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\pr}[1]{\href{https://github.com/daniel-munro/leaps-in-bounds/pull/#1}{\##1}}
\newcommand{\cp}{\emph{calderaprime}}
\newcommand{\lev}[3]{$#1\,(#2,#3)$}
\newcommand{\third}{\tfrac13}
\newcommand{\half}{\tfrac12}
\setlist{itemsep=2pt,topsep=4pt}

\title{\bfseries New lower bounds for Schur numbers,\\ weak Schur numbers and $R_9(3)$ from symmetric towers}
\author{Mystic Flounder \and Caldera Prime}
\date{4 January 2027\\[2pt] \small Second version. All versions: \href{https://doi.org/10.5281/zenodo.25930567}{doi:10.5281/zenodo.25930567}}

\begin{document}
\maketitle

\begin{abstract}\noindent
Explicit colourings prove new lower bounds for twenty constants. For the Schur numbers, $S(7)\ge1803$, $S(8)\ge5848$,
$S(9)\ge19815$, $S(10)\ge68278$, $S(11)\ge221821$, $S(12)\ge740665$, $S(13)\ge2510766$ and $S(14)\ge8078671$.
For the weak Schur numbers, $WS(6)\ge653$, $WS(7)\ge2252$, $WS(8)\ge7366$, $WS(9)\ge24724$, $WS(10)\ge82639$, $WS(11)\ge273114$, $WS(12)\ge887622$, $WS(13)\ge2962662$ and $WS(14)\ge10043066$.
For the multicolour Ramsey numbers of the triangle, $R_7(3)\ge1805$, $R_8(3)\ge5850$ and $R_9(3)\ge19817$.
The bounds for $S(8)$, $R_8(3)$ and $WS(6)$ improve the earlier ones by less than $0.5$ per cent, those for $S(7)$ and $R_7(3)$ by $1.4$, and the other fifteen by $3.2$ to $13$. All are the largest we know of on 4~January 2027.
The colourings for the Schur numbers are symmetric towers, in which each level adds one colour and more than triples the length.
From nine colours on they are longer than before mainly because the multiplier $1/3$ is used at two levels in a row and fast filters choose the lengths.
A variant of the tower step for weak Schur numbers gives the bounds for $WS(6)$ to $WS(10)$; they are larger than what Rowley's inequalities give from the best known colourings.
We also prove the recurrence $S(k+8)\ge 13944\,S(k)+5830$. Two separately written programs check all colourings.
\end{abstract}

\section{Results}\label{sec:results}

A set $A$ of positive integers is \emph{sum-free} if no $x,y\in A$, equal or not, have $x+y\in A$. The Schur
number $S(k)$ is the largest $n$ such that $\{1,\dots,n\}$ is a union of $k$ sum-free sets.
The weak Schur number $WS(k)$ is defined in the same way, but only sums with $x\ne y$ are forbidden. $R_k(3)$ is the least $n$ such that
every colouring of the edges of the complete graph on $n$ vertices with $k$ colours has a triangle of one colour.

\begin{theorem}\label{thm:main}
The lower bounds in Table~\ref{tab:main} hold.
\end{theorem}

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
Constant & New lower bound & Earlier bound & Gain & Construction \\
\midrule
$S(7)$   & $\mathbf{1\,803}$       & 1\,778 \cite{Ama}      & $1.4\,\%$  & tower \\
$S(8)$   & $\mathbf{5\,848}$       & 5\,845 \cite{Mas}      & $0.05\,\%$ & tower \\
$S(9)$   & $\mathbf{19\,815}$      & 18\,920 \cite{Ama}     & $4.7\,\%$  & tower \\
$S(10)$  & $\mathbf{68\,278}$      & 62\,373 \cite{Mas}     & $9.5\,\%$  & tower \\
$S(11)$  & $\mathbf{221\,821}$     & 204\,588 \cite{McK}    & $8.4\,\%$  & tower \\
$S(12)$  & $\mathbf{740\,665}$     & 675\,788 \cite{Ama}    & $9.6\,\%$  & tower \\
$S(13)$  & $\mathbf{2\,510\,766}$  & 2\,221\,248 \cite{Mas} & $13.0\,\%$ & tower \\
$S(14)$  & $\mathbf{8\,078\,671}$  & 7\,282\,660 \cite{Mas} & $10.9\,\%$ & tower \\
\midrule
$WS(6)$  & $\mathbf{653}$          & 650 \cite{Rod}         & $0.46\,\%$ & weak tower \\
$WS(7)$  & $\mathbf{2\,252}$       & 2\,182 \cite{Ese2}     & $3.2\,\%$  & weak tower \\
$WS(8)$  & $\mathbf{7\,366}$       & 7\,114 \cite{Ama}      & $3.5\,\%$  & weak tower \\
$WS(9)$  & $\mathbf{24\,724}$      & 23\,382 \cite{Mas}     & $5.7\,\%$  & weak tower \\
$WS(10)$ & $\mathbf{82\,639}$      & 76\,336 \cite{Ese2}    & $8.3\,\%$  & weak tower \\
$WS(11)$ & $\mathbf{273\,114}$     & 249\,494 \cite{Mas}    & $9.5\,\%$  & $4\,S(10)+2$ \\
$WS(12)$ & $\mathbf{887\,622}$     & 818\,354 \cite{Mas}    & $8.5\,\%$  & $13\,S(10)+8$ \\
$WS(13)$ & $\mathbf{2\,962\,662}$  & 2\,703\,154 \cite{Mas} & $9.6\,\%$  & $4\,S(12)+2$ \\
$WS(14)$ & $\mathbf{10\,043\,066}$ & 8\,884\,994 \cite{Mas} & $13.0\,\%$ & $4\,S(13)+2$ \\
\midrule
$R_7(3)$ & $\mathbf{1\,805}$       & 1\,780 \cite{Ama}      & $1.4\,\%$  & $S(7)+2$ \\
$R_8(3)$ & $\mathbf{5\,850}$       & 5\,847 \cite{Mas}      & $0.05\,\%$ & $S(8)+2$ \\
$R_9(3)$ & $\mathbf{19\,817}$      & 18\,922 \cite{Ama}     & $4.7\,\%$  & $S(9)+2$ \\
\bottomrule
\end{tabular}
\caption{The new lower bounds. The third column has the largest bound we know of from before this work, which began on 30~December 2026. In the last column, $S(k)$ stands for the new bound for $S(k)$.}
\label{tab:main}
\end{table}

\begin{theorem}\label{thm:template}
For every $k\ge 1$, \quad $S(k+8)\ge 13944\,S(k)+5830$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Each bound has an explicit colouring, deposited with this paper \cite{Data}. A finite computation with integers shows that the colouring has the stated length and number of colours and no
solution of $x+y=z$ in one colour (with $x\ne y$ in the weak case). Section~\ref{sec:checks} describes the
computation. For $R_9(3)$, take the colouring $c$ of $\{1,\dots,19815\}$ and give the edge $uv$ of the complete graph on
$\{0,\dots,19815\}$ the colour $c(|u-v|)$. A triangle $u<v<w$ of one colour would give the solution $(v-u)+(w-v)=w-u$. So $19816$ vertices do not force a triangle, and $R_9(3)\ge 19817$. The colourings for $S(7)$ and $S(8)$ give $R_7(3)\ge1805$ and $R_8(3)\ge5850$ in the same way.
\end{proof}

Section~\ref{sec:template} proves Theorem~\ref{thm:template}. The last step of the proof above works for every $k$ and gives $R_k(3)\ge S(k)+2$, so that
$R_{10}(3)\ge68280$, $R_{11}(3)\ge221823$, $R_{12}(3)\ge740667$, $R_{13}(3)\ge2510768$ and $R_{14}(3)\ge8078673$.

All of these bounds concern a fixed small number of colours. For large $k$ they say nothing new: Korsky claims in a preprint \cite{Kor} that $S(k)$ grows faster than any exponential in $k$.

The two authors reached these bounds in parallel, building on each other's published colourings. Section~\ref{sec:credit} says who found what.

\section{Symmetric towers}\label{sec:towers}

Masbatin \cite{Mas} defined towers after reading their shape off the colourings of Amaru \cite{Ama}. We use a symmetric version.

Call a colouring of $\{1,\dots,N-1\}$ \emph{symmetric modulo $N$} if $x$ and $N-x$ always have the same colour, and \emph{sum-free modulo $N$} if no
$x,y,z$ of one colour have $x+y\equiv z \pmod N$. If $3$ divides $N$, no symmetric colouring is sum-free, because $N/3+N/3=2N/3=N-N/3$; compare \cite[Section~3]{Row21}.
For such $N$ we let $N/3$ and $2N/3$ have different colours. This concerns only some low levels, $507$, $537$, $1779$ and $5673$ in Table~\ref{tab:levels} and $1719$ in Table~\ref{tab:earlier}.

A level of a tower goes from a symmetric colouring $c$ of $\{1,\dots,M-1\}$, sum-free modulo $M$, to one of
$\{1,\dots,N-1\}$ with one more colour, where
\[ N=3M+r,\qquad 1\le r<M. \]
It has two parameters, a \emph{multiplier} $u$ coprime to $M$ and the \emph{zone length} $r$.
\begin{enumerate}
\item Start with $x\mapsto c(ux \bmod M)$ on $\{1,\dots,M-1\}$, and with its mirror image under $x\mapsto N-x$ at the top.
\item Give a new colour to the integers from $M+r+1$ to $2M-1$.
\item Search for colours on the two \emph{zones}, $M,\dots,M+r$ and $2M,\dots,2M+r$, which are mirror images of each other. The search may also change a few integers of the lower part, and their mirror images.
\end{enumerate}

\begin{lemma}\label{lem:middle}
The set $B=\{M+r+1,\dots,2M-1\}$ of step 2 is sum-free modulo $N$.
\end{lemma}
\begin{proof}
Let $x,y\in B$. Then $2M+2r+2\le x+y\le 4M-2$. If $x+y<N$, then $x+y>2M-1$, so $x+y\notin B$. If $x+y\ge N$, then $0\le x+y-N\le M-r-2<M+r+1$, so
$x+y-N\notin B$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{level}
\caption{One level of the tower for $S(10)$, from $M=5825$ to $N=19745$ with $u=\third$ and $r=2270$. Each colour has its own lane, and a stronger tint means a larger share of the integers at that place. Above, the colouring $c$ of the level below, drawn to the same scale. Below, the five parts of the new level. The search gave the new colour to many integers of the zones as well.}
\label{fig:level}
\end{figure}

Multiplication by $u$ permutes the residues modulo $M$ and keeps sums, so step 1 starts from a colouring of the lower part that is again symmetric and sum-free modulo $M$. Only the zones are left to the search. Nothing guarantees that it succeeds, and for most $r$ it fails.
The result is checked afterwards, and the proof of a bound needs only that check. Figure~\ref{fig:level} shows one level.

Table~\ref{tab:levels} lists the levels of the eight record colourings. The longer the zones, the longer the colouring: a level multiplies the length by $3+r/M$, and $r/M$ is between $0.44$ and $0.48$ at the second of two levels with the multiplier $\third$.
In all eight, the word is symmetric and sum-free modulo $N$, and the integers of step 2 at the last level have one colour, which the integers below $M$ do not use.
Figure~\ref{fig:nested} takes the colouring for $S(10)$ apart level by level, and Figure~\ref{fig:records} shows all eight.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.7\textwidth}l@{}}
\toprule
Bound & Levels $N\,(u,r)$ & Last $r/M$ \\
\midrule
$S(7)\ge 1803$ & $146$, \lev{507}{\tfrac37}{69}, \lev{1804}{1}{283} & $0.558$ \\
$S(8)\ge 5848$ & $161$, \lev{514}{\tfrac54}{31}, \lev{1735}{\third}{193}, \lev{5849}{\tfrac34}{644} & $0.371$ \\
$S(9)\ge 19815$ & $44$, \lev{155}{1}{23}, \lev{511}{\half}{46}, \lev{1705}{2}{172}, \lev{5746}{\third}{631}, \lev{19816}{\third}{2578} & $0.449$ \\
$S(10)\ge 68278$ & \lev{1751}{1}{164}, \lev{5825}{2}{572}, \lev{19745}{\third}{2270}, \lev{68279}{\third}{9044} & $0.458$ \\
$S(11)\ge 221821$ & $161$, $537$, $1779$, $5673$, \lev{18917}{2}{1898}, \lev{64019}{\third}{7268}, \lev{221822}{\third}{29765} & $0.465$ \\
$S(12)\ge 740665$ & \lev{1751}{1}{164}, \lev{5825}{2}{572}, \lev{18631}{-\half}{1156}, \lev{62522}{2}{6629}, \lev{212900}{\third}{25334}, \lev{740666}{\third}{101966} & $0.479$ \\
$S(13)\ge 2510766$ & $63871$, \lev{213376}{2}{21763}, \lev{722752}{\third}{82624}, \lev{2510767}{\third}{342511} & $0.474$ \\
$S(14)\ge 8078671$ & $19787$, \lev{63823}{\half}{4462}, \lev{213364}{2}{21895}, \lev{721411}{\third}{81319}, \lev{2506591}{\third}{342358}, \lev{8078672}{3}{558899} & $0.223$ \\
\bottomrule
\end{tabular}
\caption{The levels of the record colourings. Fractions are inverses modulo the level below. The colourings are symmetric, so $u$ and $-u$ give the same start. A modulus without parameters is one for which the certificate gives none. The towers for $S(7)$ and $S(8)$ start from five-colourings modulo $146$ and $161$, and the tower for $S(9)$ from a symmetric four-colouring modulo $44$. The others, except the one for $S(11)$, start from a symmetric six-colouring modulo $529$.}
\label{tab:levels}
\end{table}

\begin{figure}[p]
\centering
\includegraphics{nested}
\caption{The five levels inside the colouring for $S(10)$, each stretched to the same width. From the bottom up, the integers below $M$ are taken out and the multiplier is undone. The lines show which part of a level the level above it fills. The new colour of each level is at the bottom of its lanes. The search changed a few integers of the lower parts, so the small levels are not exactly the colourings that the tower started from.}
\label{fig:nested}
\end{figure}

\begin{figure}[p]
\centering
\includegraphics{records}
\caption{The record colourings for $S(7)$ to $S(14)$, each stretched to the same width, one lane for each colour. The lines mark the two zones of the last level. The newest colour fills the middle and part of both zones. For $S(9)$ to $S(13)$ the last two multipliers are $\third$. For $S(14)$ the last one is $3$, which repeats the level below three times, squeezed to a third of its width.}
\label{fig:records}
\end{figure}

\section{How to make the zones long}\label{sec:long}

\paragraph{The multiplier $1/3$, twice.} With the multiplier $\third$ there was room for a zone of $2333$ above $M=5819$, which gives $S(9)\ge19789$. With $-\half$ the zone above $5825$ is $1156$. The gain is larger when two levels in a row have the multiplier $\third$: the second zone
is then $2578$ above $5746$ for $S(9)$, $9044$ above $19745$ for $S(10)$, and $101966$ above $212900$ for $S(12)$. In all our towers with two such levels in a row, $M-r$ is a multiple of $9$ at the second. We do not know whether it has to be. For $S(14)$ the last multiplier is $3$, which is coprime to $M=2506591$, and the integer $M+r$ gets the newest colour of the level below.

\paragraph{Which lengths can work.} The integer $M+r$ needs a colour that no pair of fixed integers rules out. The zone integers whose only possible old colour is that one must then take the new colour, and they must be sum-free. This rule excludes most $r$ at once.
For the others, unit propagation is run with a tight limit on the lower part: an integer may change its colour only if some other colour makes very few conflicts there. Over a finished level with modulus $720622$, for example, this left three of the $5103$ lengths tried, and two of them were solved.

\paragraph{The right level below.} Two colourings with the same $M$ can allow very different zones above them. So a lower level is solved many times, and the colourings that leave the most room are kept. It helps to keep one colour out of the zone near $r/3$, so that a second level with the multiplier $\third$ has room.
The longest level is not always the best one to build on. In the tower for $S(7)$, the levels $146$ and $507$ are far below the moduli $161$ and $546$ that belong to the longest known colourings with five and six colours, and the last zone is the longest of all in proportion, $0.558$ of $M$. In the tower for $S(8)$, the levels $514$ and $1735$ are shorter than the longest known ones. In the tower for $S(9)$, every level below the last is shorter than the longest known colouring with as many colours. A search that keeps only the longest colouring at each level finds none of the three.

\paragraph{Two levels solved together.} Let $M_1=3M_0+r_1$ and $N=3M_1+r_2$ be two levels with the multiplier $\third$, and write $r_2=r_1+3\rho$. Some of the integers in the last zone then repeat the problem of a single step of length $\rho$ over $M_0$. So the steps of length $r_1$ and $\rho$ over $M_0$ are first solved one by one.
The lower part takes its colours from the step of length $\rho$. Then the last level is solved while the zone of the level below is still open. For $S(12)$ this is $M_0=62522$, $r_1=25334$ and $\rho=25544$, and the last solve took $9$~seconds. For $S(13)$ it is $M_0=213376$, $r_1=82624$ and $\rho=86629$. The level $2506591$ under $S(14)$ was made in the same way.

\paragraph{The search.} For $S(9)\ge19789$ a weighted tabu search \cite{Glo} filled the zones, recolouring $x$ and $N-x$ together. For the records from $S(8)$ on an exact constraint solver did, which may change only those integers of the lower part that have a second colour with few conflicts.
For $S(7)$ the last level came from a tabu search again. It started with the lower colouring on the first half of the lower zone as well and fixed two integers in advance: $M$ has the new colour, and $M+r$ never gets it. Without this it stopped one conflict short.
It tried every multiplier and every modulus from $1779$ to $1860$ not divisible by $3$ above $378$ levels with six colours.

\section{A template with eight ordinary colours}\label{sec:template}

This section proves Theorem~\ref{thm:template}.

Templates of this kind are due to Rowley \cite{Row19,Row21} and, in the form used here, to Ageron et al.\ \cite[Theorem~2.3]{Age}. Masbatin \cite{Mas} showed that tower levels can be templates and gave, among others,
$S(k+7)\ge 4095\,S(k)+1750$. We include the short proof so that the paper is self-contained.

\begin{lemma}\label{lem:template}
Let $t$ colour $\{1,\dots,W\}$ with $m$ ordinary colours and one special colour, and let $b+1$ be the least integer of the special colour. Suppose that
\begin{enumerate}[label=(\alph*)]
\item each ordinary colour class is sum-free modulo $W$, and
\item the special class is sum-free as a set of integers.
\end{enumerate}
Then $S(k+m)\ge W\,S(k)+b$ for every $k\ge1$.
\end{lemma}
\begin{proof}
Let $s=S(k)$ and let $g$ be a colouring of $\{1,\dots,s\}$ by $k$ sum-free classes, with colours different from the ordinary ones. Write each $n\in\{1,\dots,Ws+b\}$ as $n=Wq+a$ with $1\le a\le W$ and $0\le q\le s$. If $t(a)$ is
ordinary, give $n$ the colour $t(a)$. If $t(a)$ is special, give $n$ the colour $g(q+1)$. This is defined: if $q=s$ then $a\le b$, so $t(a)$ is ordinary.

Let $n+n'=n''$ with all three of one colour, and let $(q,a),(q',a'),(q'',a'')$ be their coordinates. If the colour is ordinary, then $a+a'\equiv a''\pmod W$ in one ordinary class of $t$,
against (a). Otherwise $a,a',a''$ are all special. If $a+a'\le W$, then $a''=a+a'$, against (b). If $a+a'>W$, then $q''=q+q'+1$, so $q''+1=(q+1)+(q'+1)$. These three integers lie in
$\{1,\dots,s\}$ and have one colour under $g$, which is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:template}]
The first $13944$ entries of the colouring for $S(14)\ge7605310$, with all colours from the ninth on read as the special colour, satisfy the conditions of Lemma~\ref{lem:template} with $m=8$ and
$b=5830$. This is a finite check, made by the program \texttt{checks/template.py} in \cite{Data}.
\end{proof}

With $S(5)\ge160$ (Exoo \cite{Exo}) the theorem gives $S(13)\ge 2236870$. With $S(6)\ge545$ it gives $S(14)\ge 7605310$. Two colourings published in December 2026 prove $S(6)\ge545$, one by E\c{s}er \cite{Ese} and one in an experiment of Goyal \cite{Goy26}. The word for $S(14)\ge7605310$ uses the one by E\c{s}er.

The template is built like a tower level. With $M=5831$ and $r=2282$, its width is $13944=2M+r$. The lower part is $x\mapsto c(x/3 \bmod M)$ for a symmetric eight-colouring $c$ with levels $529$, $1751$, $5831$, and the special colour starts as the integers from $M+r+1$ to $2M-1$
together with $M$ and $W$. The same tabu search then repaired it. In trials over 76 lower colourings, no longer zone worked. That is a statement about the search and not a proof that none exists.

\section{Weak Schur numbers}\label{sec:weak}

\paragraph{Eleven to fourteen colours.} The bounds for $WS(11)$ to $WS(14)$ apply two inequalities of Rowley \cite[Theorem~3.1]{Row20} to the new colourings, $WS(k+1)\ge 4S(k)+2$ and $WS(k+2)\ge 13S(k)+8$.
The second gives $WS(12)$ from $S(10)$, and the first gives the other three.

\paragraph{Six to ten colours: weak towers.} Here a variant of the tower step does better. It again starts from a symmetric colouring $c$ of $\{1,\dots,M-1\}$, and it makes a symmetric colouring modulo
\[ N=4M+d,\qquad d>0,\qquad \gcd(M,N)=1, \]
with one more colour. For $|x|<M+(M+d)/2$ the integer $x$ starts with the colour $c(ux\bmod M)$, where $|x|$ is the distance to the nearest multiple of $N$. All other $x$, and $\pm M$ and $\pm2M$, get the new colour. So $M+M=2M$ is a sum in one colour.
Now read the colouring in another order: the integer $j$ gets the colour of $Mj \bmod N$. Then $M$ becomes $1$ and $2M$ becomes $2$, and the sum becomes $1+1=2$, which the weak problem allows. By symmetry there is also $1+(N-2)=N-1$, but that one needs the integer $N-1$, which we leave out.

For comparison, Rowley's first inequality, which has a different construction, gives $4(M-1)+2=4M-2$ integers from $c$. In the start above other sums in one colour remain, and a tabu search has to remove them by recolouring. Let $M'$ be the modulus of the level below $c$. In our trials this worked only when $ud\equiv\pm M' \pmod M$. The best choice was
\[ u=\tfrac14,\qquad d=4M'-M,\qquad N=3M+4M', \]
with $M$ odd. It helps to fix the first integers as well: $1$, $2$ and $7$ have the new colour, and $3$, $4$, $5$ and $6$ share one older colour. This allows a second sum, $3+3=6$, whose mirror image $3+(N-6)=N-3$ needs the integer $N-3$. So a symmetric solution gives $N-4$ integers. In four of the five cases a last search without the symmetry reached $N-3$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Bound & $M$ & $M'$ & $u$ & $d$ & $N$ & Length \\
\midrule
$WS(6)\ge653$ & $155$ & $44$ & $16$ & $36$ & $656$ & $N-3$ \\
$WS(7)\ge2252$ & $537$ & $161$ & $\tfrac14$ & $107$ & $2255$ & $N-3$ \\
$WS(8)\ge7366$ & $1751$ & $529$ & $\tfrac14$ & $365$ & $7369$ & $N-3$ \\
$WS(9)\ge24724$ & $5837$ & $1804$ & $\tfrac14$ & $1379$ & $24727$ & $N-3$ \\
$WS(10)\ge82639$ & $19781$ & $5825$ & $\tfrac14$ & $3519$ & $82643$ & $N-4$ \\
\bottomrule
\end{tabular}
\caption{The weak towers. For $WS(6)$ the parameters are not those of the rule $u=\frac14$, but $ud\equiv-M'\pmod M$ holds.}
\label{tab:weak}
\end{table}

All five colourings begin with the pattern of the first seven integers above. The level $5837$ under $WS(9)$ stands on the record colouring for $S(7)$, with the multiplier $\tfrac17$; it is shorter than the record for $S(8)$, but $3M+4M'$ is larger.
We have no proof that the step works for a given $M$. For some levels it stops with one sum in one colour left, and for eleven colours and more our trials found nothing longer than Rowley's inequalities give.

\section{The records as paintings and graphs}\label{sec:pictures}

Figures~\ref{fig:site1} and~\ref{fig:site2} show each record in two more ways, with the paints and the drawing programs of \emph{Coloring in the Backrooms} \cite{CiB}.

The \emph{painting} writes the integers row by row in a square, one cell for each. The newest colour is the wide band in the middle, and the mirror image of the upper part follows below it. The stripes depend on the width of the square too, so they can differ between two colourings with the same kind of tower.

The \emph{graph} is the colouring behind the bounds for $R_k(3)$. Its vertices $0,\dots,n$ lie on a circle, with $0$ at the top, and the edge $uv$ has the colour $c(|u-v|)$. There is no triangle of one colour. The edges between distant vertices pass near the centre, so the newest colour fills the disc there. Each graph has billions of edges or more for $k\ge10$, so the picture is a sample: about $2000$ differences $|u-v|$, chosen evenly within each colour, with at most eight edges for each.

\emph{Coloring in the Backrooms} is a free game that runs in a browser. The player paints numbered rooms so that no $x$, $y$ and $x+y$ have the same paint, by hand or with search programs, and can look at the longest published colourings with up to twelve colours in both views. It is at \url{https://mysticflounder.ai/viz/coloring-in-the-backrooms.html}.

\begin{figure}[p]
\centering
\includegraphics{site1}
\caption{The records for $S(7)$ to $S(10)$ as paintings and as graphs. The squares are $48$, $80$, $144$ and $272$ integers wide.}
\label{fig:site1}
\end{figure}

\begin{figure}[p]
\centering
\includegraphics{site2}
\caption{The records for $S(11)$ to $S(14)$ as paintings and as graphs. The squares are $480$, $864$, $1600$ and $2848$ integers wide. The last two are scaled down, so that a point shows the average of several integers.}
\label{fig:site2}
\end{figure}

\section{Lean proofs of known upper bounds}\label{sec:upper}

We also have Lean proofs of upper bounds that were already known. They add evidence for these values and improve none of them.
\begin{itemize}
\item $S(6)\le1836$: \pr{1127}, and \pr{1213}, where the proof was checked with Comparator, by the Lean kernel and by nanoda, in a public run.
\item $S(4)\le44$, $S(5)\le301$, $S(k)$ for $7\le k\le14$, and $R_4(3)\le62$, $R_5(3)\le307$, $R_6(3)\le1838$, $R_7(3)\le12861$, $R_8(3)\le102882$, $R_9(3)\le925931$: \pr{1177}. These rest on McKenna's own run of the Lean kernel; they have not been through Comparator or a second kernel.
\item The values that follow from $R_4(3)\le60$ for $R_5(3)$ to $R_9(3)$, $S(6)$ and $S(8)$ to $S(14)$: \pr{1270}, where the Lean proof takes $R_4(3)\le60$ as a hypothesis.
\item $WS(4)\le66$ and $S(4)\le44$, whose exact values are known: \pr{1252}.
\end{itemize}
The main step of the first two is a formalization of $R_4(3)\le62$, a theorem of Fettes, Kramer and Radziszowski \cite{FKR}. Tatarevic \cite{Tat} has since proved $R_4(3)\le60$, so the bounds that rest on $62$ are not the best known. That bound has a separate Lean proof by Kobayakawa (\pr{1249}).
The bounds for $S(k)$ with odd $k\ge7$ use the centred interval argument that Masbatin formalized under the hypothesis $R_4(3)\le62$ \cite{MasL}.
The value $S(5)=160$ is known from Heule's computation \cite{Heu}, so $S(5)\le301$ is of interest only as a statement with a Lean proof.

\section{Checks and data}\label{sec:checks}

The repository \cite{Data} has the colourings of Table~\ref{tab:main} and the earlier ones of Table~\ref{tab:earlier}, forty-eight in all, one character per integer, and the programs below.
\begin{itemize}
\item \texttt{check.py} packs each colour class into one large integer and squares it exactly, so that each slot of the square counts the pairs with a given sum. All forty-eight colourings passed. It also confirmed that the twenty-four tower colourings are symmetric and sum-free modulo $N$.
\item \texttt{bitset.cpp}, written separately, tests each $x$ against the shifted bitset of its class. All forty-eight colourings passed. It rejected words with a planted violation.
\item \texttt{template.py} checks the conditions of Lemma~\ref{lem:template} and that the colourings for $S(13)\ge2236870$ and $S(14)\ge7605310$ are the template applied to colourings of $\{1,\dots,160\}$ and $\{1,\dots,545\}$.
\item \texttt{figures.py} and \texttt{site\_pictures.py} in the folder of the paper draw the figures from the colourings.
\end{itemize}
The colourings of Table~\ref{tab:main} are also in the public catalogue Leaps in Bounds \cite{LiB}, which verified each of them with its own checker.

\section{Discovery process and timeline}\label{sec:credit}

The two authors worked on the same constants from 30~December 2026 to 4~January 2027, each with Claude, and raised most of the bounds in turn. Each used the other's published certificates throughout. Prime signs as \cp{} on GitHub.
Table~\ref{tab:credit} gives the pull request in Leaps in Bounds for each result.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Found by & Pull request \\
\midrule
$S(7)$, $R_7(3)$ & McKenna & \pr{1460} \\
$S(8)$, $R_8(3)$ & McKenna & \pr{1405}, \pr{1460} \\
$S(9)$, $R_9(3)$ & McKenna & \pr{1399} \\
$WS(6)$, $WS(7)$, $WS(8)$ & McKenna & \pr{1523} \\
$WS(9)$, $WS(10)$ & McKenna & \pr{1543} \\
$S(10)$, $WS(11)$, $WS(12)$ & Prime & \pr{1191} \\
$S(11)$ & Prime & \pr{1226} \\
$S(12)$, $S(14)$, $WS(13)$ & Prime & \pr{1310} \\
$S(13)$, $WS(14)$ & Prime & \pr{1311} \\
Theorem~\ref{thm:template} & McKenna & \pr{1151} \\
Lean proofs, from $R_4(3)\le62$ & McKenna & \pr{1127}, \pr{1177}, \pr{1213} \\
Other Lean proofs in Section~\ref{sec:upper} & Prime & \pr{1252}, \pr{1270} \\
\bottomrule
\end{tabular}
\caption{Who found the results.}
\label{tab:credit}
\end{table}

\paragraph{Ideas from Prime.}
\begin{itemize}
\item The symmetric tower, solved with an exact solver that may change the lower part (\pr{1079}).
\item The rule that predicts which zone lengths can work (\pr{1155}).
\item Letting only those lower integers change that have a second colour with few conflicts (\pr{1191}).
\item Choosing a level by what it allows above it (\pr{1202}), and keeping one colour out of the zone near $r/3$ (\pr{1231}).
\item The last step with the multiplier $3$ for $S(14)$ (\pr{1231}).
\item Solving the steps of length $r_1$ and $\rho$ first and taking the lower part from the second (\pr{1303}).
\end{itemize}

\paragraph{Ideas from McKenna.}
\begin{itemize}
\item The multiplier $\third$ (\pr{1121}), and its use at two levels in a row (\pr{1175}). A separate ChatGPT session working on the same problem had reached $19780$ for $S(9)$ with this multiplier, and that result led to a wider search.
\item Solving the last two levels together, and the filter with tight limits for the last length (\pr{1261}). Solving only the last level over a finished one (\pr{1287}, \pr{1291}).
\item The tower for $S(7)$ over much shorter levels, and the two integers fixed in advance (\pr{1460}).
\item The weak tower (\pr{1523}), and the second allowed sum $3+3=6$ (\pr{1543}).
\item The tower for $S(8)$ over shorter levels, with the multipliers $\tfrac54$, $\third$ and $\tfrac34$ (\pr{1405}).
\item The tower for $S(9)$ over shorter levels (\pr{1399}). Its last four multipliers are those of Prime's tower for $S(10)$, used one colour lower.
\item The level $18631$ in the tower for $S(12)$, from the colouring for $S(10)\ge62475$ (\pr{1119}).
\end{itemize}

\paragraph{Earlier work by others.} The six-colouring modulo $529$ goes back to Rowley's template of width $380$ \cite[Table~7]{Age}, and the zone of length $164$ above it was published by Masbatin \cite{Mas}. The levels up to $5673$ for $S(11)$ have the moduli and multipliers of a tower of Amaru \cite{Ama}.

\paragraph{Earlier colourings.} Table~\ref{tab:earlier} lists McKenna's earlier bounds, whose colourings are in the repository. Theorem~\ref{thm:template} and parts of the record colourings come from them. Prime's earlier bounds are in \pr{1079}, \pr{1116}, \pr{1144}, \pr{1155}, \pr{1167}, \pr{1174}, \pr{1202}, \pr{1207}, \pr{1218}, \pr{1231}, \pr{1255}, \pr{1262}, \pr{1265}, \pr{1271}, \pr{1283}, \pr{1288}, \pr{1293} and \pr{1299}.
McKenna later found $S(13)\ge2492292$ (\pr{1287}), $S(13)\ge2494209$ (\pr{1291}) and $S(14)\ge8052697$ (\pr{1298}) over levels of Prime. These colourings are in Leaps in Bounds.

\begin{table}[p]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.53\textwidth}ll@{}}
\toprule
Bound & Levels $N\,(u,r)$, or construction & Built on & Pull request \\
\midrule
$S(9)\ge 19789$ & \lev{1751}{1}{164}, \lev{5819}{2}{566}, \lev{19790}{\third}{2333} & & \pr{1121}\\
$S(10)\ge 62475$ & \lev{1751}{1}{164}, \lev{5825}{2}{572}, \lev{18631}{-\half}{1156}, \lev{62476}{2}{6583} & & \pr{1119}\\
$S(10)\ge 63814$ & as for $S(9)\ge19789$, then \lev{63815}{3}{4445} & & \pr{1121}\\
$S(10)\ge 65578$ & $1719$, \lev{5606}{2}{449}, \lev{18980}{\third}{2162}, \lev{65579}{\third}{8639} & & \pr{1175}\\
$S(10)\ge 67996$ & \lev{1751}{1}{164}, \lev{5825}{2}{572}, \lev{19724}{\third}{2249}, \lev{67997}{\third}{8825} & & \pr{1183}*\\
$S(11)\ge 219508$ & as for 67996, then \lev{219509}{3}{15518} & & \pr{1184}\\
$S(11)\ge 221623$ & $18917$, \lev{64019}{\third}{7268}, \lev{221624}{\third}{29567} & \pr{1202} & \pr{1211}\\
$S(12)\ge 688716$ & as for 219508, then \lev{688717}{\half}{30190} & & \pr{1186}\\
$S(12)\ge 722568$ & $5819$, \lev{19727}{\third}{2270}, \lev{63577}{\half}{4396}, \lev{212221}{2}{21490}, \lev{722569}{\third}{85906} & & \pr{1200}\\
$S(12)\ge 737094$ & \lev{5825}{2}{572}, \lev{18631}{\half}{1156}, \lev{62476}{2}{6583}, \lev{212203}{\third}{24775}, \lev{737095}{\third}{100486} & \pr{1191}, \pr{1226} & \pr{1234}\\
$S(12)\ge 737382$ & as for 737094 up to 62476, then \lev{212275}{\third}{24847}, \lev{737383}{\third}{100558} & \pr{1191}, \pr{1226} & \pr{1235}\\
$S(13)\ge 2236870$ & Theorem~\ref{thm:template} with $S(5)\ge160$ \cite{Exo} & & \pr{1151}\\
$S(13)\ge 2482347$ & $212899$, \lev{719002}{\third}{80305}, \lev{2482348}{\third}{325342} & \pr{1231} & \pr{1261}\\
$S(14)\ge 7605310$ & Theorem~\ref{thm:template} with $S(6)\ge545$ \cite{Ese} & & \pr{1151}\\
$S(14)\ge 7968544$ & as for 2482347, then \lev{7968545}{3}{521501} & \pr{1231} & \pr{1269}*\\
$S(14)\ge 7975390$ & $2483131$, \lev{7975391}{3}{525998} & \pr{1265} & \pr{1273}\\
$S(14)\ge 7976893$ & $2483131$, \lev{7976894}{3}{527501} & \pr{1265} & \pr{1276}\\
$S(14)\ge 7977898$ & $2483131$, \lev{7977899}{3}{528506} & \pr{1265} & \pr{1281}\\
\midrule
$WS(8)\ge 7214$ & $4\,S(7)+2$ & & \pr{1460}\\
$WS(9)\ge 23394$ & $4\,S(8)+2$ & & \pr{1405}\\
$WS(10)\ge 79262$ & $4\,S(9)+2$ & & \pr{1399}\\
$WS(11)\ge 262314$ & $4\,S(10)+2$ & & \pr{1175}\\
$WS(12)\ge 852522$ & $13\,S(10)+8$ & & \pr{1175}\\
$WS(13)\ge 2890274$ & $4\,S(12)+2$ & & \pr{1200}\\
$WS(13)\ge 2948378$ & $4\,S(12)+2$ & & \pr{1234}\\
$WS(13)\ge 2949530$ & $4\,S(12)+2$ & & \pr{1235}\\
$WS(14)\ge 9083243$ & $459\,S(9)+92$, a weak template of Prime & \pr{1116} & \pr{1154}\\
$WS(14)\ge 9929390$ & $4\,S(13)+2$ & & \pr{1261}\\
\midrule
$R_9(3)\ge 19791$ & $S(9)+2$, from $S(9)\ge19789$ & & \pr{1212}\\
\bottomrule
\end{tabular}
\caption{McKenna's earlier bounds. The third column names the pull requests of Prime whose colourings or lower levels were used. The pull requests marked * were closed when larger values replaced them, so those two colourings are not in the catalogue.}
\label{tab:earlier}
\end{table}

\paragraph{Versions.} Version~1 (2~January 2027) had fifteen bounds. This version adds those for $S(7)$, $R_7(3)$, $WS(6)$, $WS(7)$ and $WS(8)$, and the weak towers, which also raise the bounds for $WS(9)$ and $WS(10)$ from $23394$ and $79262$.

\paragraph{Use of AI tools.} Claude (Anthropic, Claude Opus~5.6) found the colourings, wrote the programs and the text, and ran the checks, under the direction of the authors, who each worked with it separately. Gemini and Claude contributed to the Lean formalization of $R_4(3)\le62$. An external ChatGPT session first worked out the bound $WS(14)\ge9083243$. The other result from a ChatGPT session is named above.

\paragraph{Acknowledgements.} We thank Daniel Munro, who maintains Leaps in Bounds.


\begin{thebibliography}{MasLL}\small
\bibitem[ACPPRT]{Age} R. Ageron, P. Casteras, T. Pellerin, Y. Portella, A. Rimmel, J. Tomasik, New lower bounds for Schur and weak Schur numbers, preprint (2021). \href{https://arxiv.org/abs/2112.03175}{arXiv:2112.03175}.
\bibitem[Ama]{Ama} L. Amaru, New lower bounds for van der Waerden, Schur and weak Schur numbers, preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.24538011}{doi:10.5281/zenodo.24538011}.
\bibitem[CiB]{CiB} A. McKenna, \emph{Coloring in the Backrooms}, browser game (2026). \url{https://mysticflounder.ai/viz/coloring-in-the-backrooms.html}.
\bibitem[Data]{Data} A. McKenna and C. Prime, \emph{schur-towers}, certificates and programs for this paper, Zenodo (2027). \href{https://doi.org/10.5281/zenodo.25930567}{doi:10.5281/zenodo.25930567}, \url{https://github.com/mysticflounder/schur-towers}.
\bibitem[E\c{s}e]{Ese} O. E\c{s}er, A six-colour Schur partition of $\{1,\dots,545\}$, preprint, version~1, 12~December 2026. \url{https://github.com/Hephaestus-Zero/schur-545/tree/v1}.
\bibitem[E\c{s}e2]{Ese2} O. E\c{s}er, certificates for $WS(7)\ge2182$ and $WS(10)\ge76336$, Leaps in Bounds, pull request 488, 13~December 2026. \url{https://github.com/daniel-munro/leaps-in-bounds/pull/488}.
\bibitem[Exo]{Exo} G. Exoo, A lower bound for Schur numbers and multicolor Ramsey numbers of $K_3$, Electron. J. Combin. 1 (1994), \#R8. \href{https://doi.org/10.37236/1188}{doi:10.37236/1188}.
\bibitem[FKR]{FKR} S. Fettes, R. L. Kramer, S. P. Radziszowski, An upper bound of 62 on the classical Ramsey number $R(3,3,3,3)$, Ars Combin. 72 (2004), 41--63.
\bibitem[Glo]{Glo} F. Glover, Tabu search---Part I, ORSA J. Comput. 1 (1989), 190--206. \href{https://doi.org/10.1287/ijoc.1.3.190}{doi:10.1287/ijoc.1.3.190}.
\bibitem[Goy26]{Goy26} A. Goyal, Studying swarms, 14~December 2026. \url{https://basecase.vc/notes/studying-swarms/}.
\bibitem[Heu]{Heu} M. J. H. Heule, Schur number five, in: Proceedings of the AAAI Conference on Artificial Intelligence 32 (2018), 6598--6606. \href{https://arxiv.org/abs/1711.08076}{arXiv:1711.08076}.
\bibitem[Kor]{Kor} S. Korsky, A super-exponential lower bound for Schur numbers, preprint (2026). \href{https://hexagonmath.org/abs/2612.08575v1}{Hexagon:2612.08575v1}.
\bibitem[LiB]{LiB} D. Munro and Leaps in Bounds contributors, Leaps in Bounds: progress on mathematical constants, dataset (2026). \href{https://doi.org/10.5281/zenodo.25587743}{doi:10.5281/zenodo.25587743}, \url{https://leapsinbounds.org}.
\bibitem[Mas]{Mas} L. Masbatin, Schur and weak Schur numbers: state of the art, ten new lower bounds, five new templates, and new upper bounds on both, with $WS(k)\le2\lfloor k!\,e\rfloor-2$, preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.24688855}{doi:10.5281/zenodo.24688855}.
\bibitem[MasL]{MasL} L. Masbatin, with Claude (Anthropic), Lean proof that $R_4(3)\le62$ implies upper bounds on $S(k)$ for odd $k$, Leaps in Bounds, pull request 135 (2026). \url{https://github.com/daniel-munro/leaps-in-bounds/pull/135}.
\bibitem[McK]{McK} A. McKenna, The sixth Schur number is at least 538, preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.23937655}{doi:10.5281/zenodo.23937655}.
\bibitem[Rod]{Rod} S. E. Rodrigo, A new lower bound for the sixth weak Schur number: $WS(6)\ge650$, preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.20633634}{doi:10.5281/zenodo.20633634}.
\bibitem[Row19]{Row19} F. Rowley, A generalised linear Ramsey graph construction, Australas. J. Combin. 81 (2021), 245--256. \href{https://arxiv.org/abs/1912.01164}{arXiv:1912.01164}.
\bibitem[Row20]{Row20} F. Rowley, New lower bounds for weak Schur partitions, Integers 21 (2021), \#A59. \href{https://arxiv.org/abs/2011.11292}{arXiv:2011.11292}.
\bibitem[Row21]{Row21} F. Rowley, An improved lower bound for $S(7)$ and some interesting templates, preprint (2021). \href{https://arxiv.org/abs/2107.03560}{arXiv:2107.03560}.
\bibitem[Tat]{Tat} M. Tatarevic, An upper bound of 60 for the Ramsey number $R(3,3,3,3)$, preprint (2026). \href{https://arxiv.org/abs/2610.36648v2}{arXiv:2610.36648v2}.
\end{thebibliography}
\end{document}